\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\inv}{\mathrm{inv}}
\newcommand{\law}{\mathrm{law}}

\title{How Large May the SIGReg Weight Be\\Before the Best Encoder Keeps Nuisance?}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
LeJEPA trains an encoder with two terms: the views of one image should have equal embeddings, and the embeddings of a batch should look like a standard normal sample (SIGReg). The second term can reward an encoder for keeping nuisance, that is, information that differs between the views, such as the crop position. Examples at fixed weights and a critical weight along one family of encoders are known. We determine weights that are safe against all measurable encoders, for the expected loss, if no image occurs twice in a batch, the nuisance is redrawn independently for every view and the scene can be read off from every view. If each view has its own normality test, no optimal encoder keeps nuisance, for every weight $\lambda>0$. If one test is applied to all $V$ views together, at most half of them global, this holds for $\lambda\le1/((V-1)C)$, where $C=\sum_jw_jt_j^2=2.4318$ for the nodes in a public software package that uses this form. The bound does not depend on the batch size, the number of images or the embedding dimension. For laws of scene and nuisance without atoms, embedding dimension at least 2, batches of at least 2 images and encoders that can tell global from local views it cannot be improved. For 2 global and 6 local views the safe weight is $0.0587$. For finite data we give an explicit condition under which an encoder that keeps nuisance has a smaller loss than every encoder that ignores it. For $2+6$ views, 256 of 29,000 images per batch and a nuisance rich enough to generate a normal vector, it holds from the weight $0.081$ on. All four theorems and the numbers in the last one are proved in Lean 4.
\end{abstract}

\section{Introduction}

Joint-embedding methods train an encoder such that different views of one image get equal embeddings, together with a second term that prevents a constant encoder. In LeJEPA \cite{lejepa} the second term, SIGReg, compares the embeddings of a batch with the standard normal law, by a normality test for one-dimensional projections. The sum of both terms is meant to give embeddings that are normally distributed and describe the scene, but not the nuisance: what differs between the views, such as the position of a crop or colour jitter.

The two terms can work against each other. The embeddings of several views of one scene are equal if the nuisance is ignored, and a normality test that sees them together prefers independent points. At some weight it may therefore pay to encode nuisance. In \cite{goodviews} this is shown at fixed weights by explicit examples, and in \cite[Proposition 6]{shared} a critical weight is given along one family of encoders. We ask for weights that are safe against all encoders.

\paragraph{Which embeddings enter one test.} The answer depends on a detail of the implementation. In the published algorithm \cite[Algorithm 2]{lejepa} there is one test per view, and the results are averaged over the views. In the method \texttt{lejepa} of the Python package stable-pretraining, version 0.1.8 \cite{spt}, the embeddings of all views enter one test. The two also use different nodes for the test. Our numbers are for the nodes of the package, unless stated otherwise.

\paragraph{Results.} An encoder is invariant if all views of a scene have the same embedding. Precise statements are in Section \ref{sec:results}.
\begin{itemize}
\item \emph{One test per view.} For every weight $\lambda>0$, every encoder that is not invariant has a larger loss than some invariant one (Theorem \ref{thm:perview}).
\item \emph{One test on all views.} The same holds if $\lambda\le1/((V-1)C)$, for $V$ views of which at most half are global, and if $\lambda\le1/(VC)$ for $V$ global views (Theorem \ref{thm:all}). For data without atoms, embedding dimension at least 2 and $N\ge2$, some encoder that keeps nuisance is better than all invariant ones as soon as the weight exceeds the bound (Theorem \ref{thm:sharp}).
\item \emph{Finite data.} An explicit condition under which this happens with $n$ scenes and batches of $N$ scenes (Theorem \ref{thm:finite}).
\end{itemize}
Table \ref{tab:safe} gives the numbers. The default weight $0.02$ of the package is safe in all these cases. With $2+6$ views $0.05$ is safe as well, and $0.1$ is not, for 256 images per batch and 29,000 images, if the nuisance is rich enough to generate a normal vector.

\begin{table}[ht]
\centering
\begin{tabular}{lcccc}
\toprule
views (global $+$ local) & $2+0$ & $2+2$ & $2+6$ & $2+8$\\
\midrule
one test on all views, loss $\inv+\lambda R$ & 0.205 & 0.137 & 0.0587 & 0.0456\\
one test on all views, loss $(1-\lambda)\,\inv+\lambda R$ & 0.170 & 0.120 & 0.0554 & 0.0436\\
one test per view & every $\lambda$ & every $\lambda$ & every $\lambda$ & every $\lambda$\\
\bottomrule
\end{tabular}
\caption{Safe weights for the nodes of stable-pretraining 0.1.8, rounded down. In the second row $\lambda<1$.}
\label{tab:safe}
\end{table}

\paragraph{Previous work.} Replacing the nuisance by one independent draw per scene and averaging over the draws is used in \cite[Lemma 2]{fail} for a finite model with one test per view, and in \cite[Proposition 1]{fail} it is shown, for scenes that can carry every law, that no penalty on the law of a single view rewards nuisance. Theorem \ref{thm:perview} extends this to finite data without repetition. Under exact whitening, encoders trained on two views of related scenes ignore the nuisance if there is a spectral gap \cite[Proposition 3]{platonic}. To our knowledge Theorems \ref{thm:all} to \ref{thm:finite}, for several views in one test, are new.

\section{Setting}\label{sec:setting}

Let $S$ be a scene and $U_1,\dots,U_V$ nuisances, independent of each other and of $S$ and identically distributed, redrawn for each view and each batch, with values in standard Borel spaces. View $v$ shows $(S,U_v)$ and its type, which is global for $v\le G$ and local for the other $L=V-G$ views, with $G\ge1$ and $V\ge2$. The scene can be read off from every view. The encoder is any measurable map to $\R^d$, and $h_v$ is the embedding of view $v$. A batch has $N$ scenes with $V$ views each. The scenes are drawn either without repetition from $n\ge N$ equally likely scenes, as in one shuffled epoch, or independently from a law of $S$ without atoms. So no scene occurs twice in a batch, almost surely.

The invariance term $\inv$ is the mean over scenes, views and coordinates of $(h_v-c)^2$, where $c$ is the mean of the global views of the scene. The normality test of $m$ points $z_1,\dots,z_m\in\R^d$ is
\begin{equation}\label{eq:test}
m\sum_jw_j\Bigl|\frac1m\sum_{k=1}^me^{it_j\theta\cdot z_k}-g_j\Bigr|^2,\qquad g_j=e^{-t_j^2/2},
\end{equation}
averaged over uniformly distributed unit vectors $\theta$. In stable-pretraining 0.1.8 we have $t_j=3j/16$ for $j=0,\dots,16$ and $w_j=\frac3{16}c_jg_j$ with $c_j=1$ at both ends and $c_j=2$ otherwise. We call them the nodes and weights of the package. Let $R$ be this test on all $M=NV$ embeddings (one test on all views), or the mean of the $V$ tests on $N$ embeddings each (one test per view). The loss is the expectation of $\inv+\lambda R$. Put
\[
C=\sum_jw_jt_j^2=2.4318\ldots,\qquad W=\sum_{j\ge1}w_j,\qquad W_2=\sum_{j\ge1}w_jg_j^2 .
\]
Algorithm 1 of \cite{lejepa} uses 17 equidistant nodes in $[-5,5]$ with the trapezoidal rule and the same factor $g_j$. This gives $C=2.5066$, and the safe weight of Theorem \ref{thm:all} for $2+6$ views is then $0.0569$ in place of $0.0587$.

\begin{definition}
An encoder is \emph{invariant} if all views of a scene have the same embedding, almost surely.
\end{definition}

\section{Results}\label{sec:results}

\begin{theorem}[One test per view]\label{thm:perview}
For every $\lambda>0$ and every encoder with finite loss that is not invariant there is an invariant encoder with a strictly smaller loss. The same holds if the test is replaced by any other function of the $N$ embeddings of one view, the same function for all views, whose expectation is finite for the given encoder and each view.
\end{theorem}

\begin{theorem}[One test on all views]\label{thm:all}
The first statement of Theorem \ref{thm:perview} holds for one test on all views if
\begin{equation}\label{eq:safe}
\lambda C\le\min\Bigl\{\frac{G-2+V/G}{G(V-1)},\ \frac1{V-1}\Bigr\}.
\end{equation}
The first term is the smaller one exactly if $V<2G$. So the condition is $\lambda C\le1/(V-1)$ for $V\ge2G$, and $\lambda C\le1/G$ if all views are global.
\end{theorem}

\begin{theorem}[Sharpness]\label{thm:sharp}
Let $S$ and $U_v$ have no atoms, $d\ge2$ and $N\ge2$, and take the nodes and weights of the package. If $\lambda C$ is larger than the right side of \eqref{eq:safe}, some encoder that is not invariant has a smaller loss than the infimum over all invariant encoders.
\end{theorem}

\begin{theorem}[Finite data]\label{thm:finite}
Let $S$ be uniform on $n\ge N$ scenes, drawn without repetition, $N\ge2$, $L\ge1$, and let $U_v$ be rich enough to generate a normal vector in $\R^d$. If
\begin{multline}\label{eq:finite}
\max_{0\le a\le1}\frac LV\Bigl\{\lambda\sum_jw_j\bigl[(L-1)(1-e^{-t_j^2(2a-a^2)})+2G(1-e^{-t_j^2a})\bigr]-2a\Bigr\}\\
>\lambda\Bigl[\frac{(M-V)W}{n-1}+\frac{V^2W_2}{M-V}\Bigr],
\end{multline}
some encoder that is not invariant has a smaller loss than every invariant one. For $G=2$ and $V=8$ this is the case for $\lambda\ge0.081$ if $N=256$ and $n=29{,}000$, for $\lambda\ge0.068$ if $N=256$ and $n=1.28$ million, and for $\lambda\ge0.062$ if $N=4096$ and $n=10^8$.
\end{theorem}

The condition does not contain $d$.

\section{Proofs}

For a fixed scene let $m_g$ and $v_g=\E|h_v-m_g|^2$ be the conditional mean and total variance of the embedding of a global view, $m_l$ and $v_l$ those of a local view, and $D=|m_g-m_l|^2$. In the formulas below these quantities are averaged over $S$. An encoder is invariant if and only if $v_g=v_l=D=0$, where the terms with $l$ are present only for $L>0$.

\begin{lemma}\label{lem:inv}
We have $Vd\,\E\,\inv=(G-2+V/G)\,v_g+L(v_l+D)$, and the coefficient of $v_g$ is positive.
\end{lemma}
\begin{proof}
Given the scene, the global views are independent with variance $v_g$, so they contribute $(G-1)v_g$. Each local view is independent of their mean $c$ and contributes $v_l+D+v_g/G$. The sum of the coefficients of $v_g$ is $G-1+L/G=G-2+V/G$. For $G\ge2$ this is at least $G-1>0$, and for $G=1$ it is $V-1>0$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:perview}]
Let $R_g$ and $R_l$ be the expected penalties of a global and of a local view, and let $R_\tau$ be the smaller one of those that occur. Let first $S$ be uniform on $n$ scenes. Draw $x_i$ from the law of $h_v$ given $S=i$ for a view of type $\tau$, independently for the scenes $i$. In a batch without repeated scenes the embeddings of one view are independent with these laws. So the invariant encoder that maps every view of scene $i$ to $x_i$ has, in the mean over the draws, the expected penalty $R_\tau\le\E R$. Some draw has at most the mean. Its invariance term is 0, and that of $h$ is positive by Lemma \ref{lem:inv}. If $S$ has no atoms, the scenes of a batch are independent, and a measurable function of $S$ with the law of $h_v$ takes the place of the draws.
\end{proof}

For one test on all views write $\xi=t_j\theta$. Expanding the square in \eqref{eq:test} with $m=M$, the test is the sum over $j$ with weights $w_j$ and the mean over $\theta$ of
\begin{equation}\label{eq:expand}
1+\frac1M\sum_{\text{same scene}}\cos\xi\cdot(h-h')+\frac1M\sum_{\text{different scenes}}\cos\xi\cdot(h-h')-2g_j\,\mathrm{Re}\sum e^{i\xi\cdot h}+Mg_j^2 ,
\end{equation}
where the first two sums run over ordered pairs of different views of one scene and of views of two different scenes, and the last one over all $M$ embeddings.

\begin{proof}[Proof of Theorem \ref{thm:all}]
For each scene $i$ draw $x_i$ from the mixture $\frac1V(G\,\law(h_g\mid i)+L\,\law(h_l\mid i))$, independently, and map all views of scene $i$ to $x_i$. In the mean over the draws the last two sums in \eqref{eq:expand} keep their expectation: for one scene, $\sum_v\E e^{i\xi\cdot h_v}$ is $V$ times the characteristic function of the mixture, and for two different scenes the expectations factorize. If $S$ has no atoms, use one function of $S$ with the law of the mixture over all scenes instead. The first sum becomes maximal, since all its terms are 1. So $\E R$ grows by
\begin{align}
\frac1V\sum_jw_j\E_\theta\sum_{v\ne v'}\E\bigl[1-\cos\xi\cdot(h_v-h_{v'})\bigr]
&\le\frac C{2Vd}\sum_{v\ne v'}\E|h_v-h_{v'}|^2\notag\\
&=\frac C{Vd}\bigl[G(V-1)v_g+L(V-1)v_l+GL\,D\bigr].\label{eq:grow}
\end{align}
Here we used $1-\cos x\le x^2/2$, with equality only at $x=0$, and $\E_\theta(\theta\cdot y)^2=|y|^2/d$, and that $\E|h_v-h_{v'}|^2$ is $2v_g$, $2v_l$ or $v_g+v_l+D$. The inequality is strict unless $h$ is invariant. By Lemma \ref{lem:inv} the loss changes by less than
\[
\frac1{Vd}\Bigl\{v_g\bigl[\lambda C\,G(V-1)-(G-2+V/G)\bigr]+L\,v_l\bigl[\lambda C(V-1)-1\bigr]+L\,D\bigl[\lambda C\,G-1\bigr]\Bigr\}.
\]
Under \eqref{eq:safe} the first two brackets are at most 0, and so is the third, since $V-1\ge G$ for $L>0$. Some draw has at most the mean loss.

The first term in \eqref{eq:safe} is smaller than the second if and only if $G-2+V/G<G$, that is $V<2G$. If all views are global, $V=G$ and it is $(G-1)/(G(G-1))=1/G$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:sharp}]
For an invariant encoder whose embedding has the law $\mu$ with characteristic function $\varphi$, \eqref{eq:expand} gives $\E R=\Lambda(\mu)+(V-1)\sum_jw_j$ with
\[
\Lambda(\mu)=\sum_jw_j\,\E_\theta\bigl[1+(M-V)|\varphi|^2-2Mg_j\,\mathrm{Re}\,\varphi+Mg_j^2\bigr],\qquad\varphi=\varphi(t_j\theta).
\]
Every $\mu$ occurs, as $S$ has no atoms. The functional $\Lambda$ is convex and invariant under rotations, so there are rotation-invariant laws $\mu_k$ with $\Lambda(\mu_k)\to\inf\Lambda$.

\emph{These laws keep mass at finite positive radii.} The laws of the radius under $\mu_k$ have a limit $\nu$ on $[0,\infty]$ along a subsequence. For $d\ge2$ and $j\ge1$ the characteristic function of the uniform law on the sphere of radius $r$, at the point $t_j\theta$, is continuous in $r$ with limit 0 at $\infty$. So $\Lambda$ extends continuously to the laws of the radius on $[0,\infty]$ (the term $j=0$ is constant). Laws on $[0,\infty)$ are dense there, so the infimum does not change, and $\nu$ attains it. Suppose that $\nu$ has mass only at 0 and $\infty$. Then $\varphi$ equals a constant $\alpha$ at all nodes $j\ge1$, and $\alpha$ minimizes a quadratic function on $[0,1]$, so
\[
\alpha=\min\Bigl\{1,\ \frac{M\sum_{j\ge1}w_jg_j}{(M-V)W}\Bigr\}>0 .
\]
Replace the mass at 0 by a normal law with covariance $sI$. The derivative of $\Lambda$ in $s$ at 0 is $\alpha\bigl[M\sum_jw_jt_j^2g_j-(M-V)\alpha C\bigr]$. We show that it is negative, which contradicts minimality. The number $\sum_jw_jt_j^2g_j/C=0.364\ldots$ is a mean of the decreasing sequence $g_j$, $j\ge1$, with weights proportional to $w_jt_j^2$. It is smaller than the mean $\sum_{j\ge1}w_jg_j/W$ with weights proportional to $w_j$, because the factors $t_j^2$ move weight to larger $j$. This settles the case $\alpha<1$. For $\alpha=1$ it is enough that $(M-V)/M=1-1/N\ge1/2>0.365$. So there are $0<r_0<R_0$ and $\kappa>0$ with $\mu_k(r_0\le|x|\le R_0)\ge\kappa$ for infinitely many $k$.

\emph{The better encoder.} Let $X=X(S)$ have the law $\mu_k$ and suppose first that $L\ge1$ and $\lambda C>1/(V-1)$. All global views get $h=X$. Local view $v$ gets $h=O_vX$ if $r_0\le|X|\le R_0$, and $h=X$ otherwise, where $O_v$ is a rotation by the angle $\pm\varepsilon$, with random sign, in a uniformly random plane, computed from $U_v$. Every view has the law $\mu_k$, and views of different scenes are independent, so the last two sums in \eqref{eq:expand} have the same expectation as for the invariant encoder $X$. For $X$ in the shell, $\E[O_vX\mid X]=(1-\frac2d(1-\cos\varepsilon))X$. Hence $v_l=\frac2d\varepsilon^2|X|^2(1+O(\varepsilon^2))$, $D=O(\varepsilon^4)|X|^2$ and $v_g=0$. Since $|h_v-h_{v'}|\le2\varepsilon R_0$ and $1-\cos x\ge x^2/2-x^4/24$, the inequality in \eqref{eq:grow} is an equality up to a factor $1+O(\varepsilon^2)$, with a constant that depends on $R_0$ and $d$ only. So the loss minus the infimum over the invariant encoders is
\[
\lambda\bigl(\Lambda(\mu_k)-\inf\Lambda\bigr)+\frac{L\,v_l}{Vd}\bigl[1-\lambda C(V-1)+O(\varepsilon^2)\bigr],
\]
with $v_l$ averaged over $S$. Choose $\varepsilon$ so small that the bracket is negative. The averaged $v_l$ is at least $\kappa\frac2d\varepsilon^2r_0^2(1+O(\varepsilon^2))$, which does not depend on $k$, and the first term tends to 0. So the difference is negative for large $k$.

Now let $\lambda C>(G-2+V/G)/(G(V-1))$. Rotate the global views instead: $h=O_vX$ for $v\le G$ and $X$ in the shell, and $h=X$ otherwise. Again every view has the law $\mu_k$. Now $v_l=0$, $v_g=\frac2d\varepsilon^2|X|^2(1+O(\varepsilon^2))$ and $D=O(\varepsilon^4)|X|^2$, and the second term of the difference becomes
\[
\frac{v_g}{Vd}\bigl[G-2+V/G-\lambda C\,G(V-1)+O(\varepsilon^2)\bigr].
\]
The rest is the same. If all views are global, the first term of the minimum in \eqref{eq:safe} is the smaller one, so this case covers all weights above the bound.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:finite}]
\emph{Invariant encoders.} Let $\varphi$ be the characteristic function of the uniform law on the $n$ embeddings. Two different scenes of a batch give
\[
\E\cos\xi\cdot(h-h')=\frac{n|\varphi|^2-1}{n-1}\ge|\varphi|^2-\frac1{n-1}.
\]
Minimizing $(M-V)x^2-2Mg_jx$ over real $x$, we obtain from \eqref{eq:expand}
\[
\E R\ge\sum_{j\ge1}w_j\Bigl[V-\frac{M-V}{n-1}-\frac{M^2g_j^2}{M-V}+Mg_j^2\Bigr].
\]

\emph{An encoder with noise.} Let $y_i$ be independent standard normal vectors, one per scene. Put $h=y_i$ for global views and $h=(1-a)y_i+\sqrt{2a-a^2}\,Z_v$ for local ones, where $Z_v$ is standard normal and computed from $U_v$. Then $\E\,\inv=2La/V$ in the mean over the $y_i$, since $\E|h-y_i|^2=(a^2+2a-a^2)d$. In this mean the pairs from different scenes give $g_j^2$, the linear terms $g_j$, two global views of one scene 1, two local ones $e^{-t_j^2(2a-a^2)}$, and a global and a local one $e^{-t_j^2a}$. We subtract the two values. The terms with $g_j^2$ of the noisy encoder add up to $(M-V)-2M+M=-V$, and $-V+M^2/(M-V)-M=V^2/(M-V)$. So the mean loss is below the lower bound for the invariant encoders if \eqref{eq:finite} holds. Some choice of the $y_i$ has at most the mean loss. This encoder is not invariant: the expression in \eqref{eq:finite} is 0 at $a=0$ and the right side is not negative, so $a>0$.

\emph{Numbers.} For $G=2$ and $V=8$ the condition \eqref{eq:finite} is checked at the three stated weights by evaluating it at one suitable $a$. The left side minus the right side is a maximum of functions that are affine in $\lambda$, hence convex in $\lambda$, and it is 0 at $\lambda=0$. So once it is positive it stays positive for all larger weights.
\end{proof}

\section{Remarks}

\begin{remark}
Only pairs of views of one scene inside one test reward nuisance. An invariant encoder can copy everything else that a noisy one gains, by using one fixed draw of the nuisance per scene. Testing each view separately, as in \cite{lejepa}, removes the threshold.
\end{remark}

\begin{remark}
The factor $m$ in the test \eqref{eq:test} does not move the threshold in Theorem \ref{thm:all}. In \cite{shared} the critical weight falls with the batch size. There is no contradiction: there the encoders are compared along one given family, with one test per view and at fixed gain per sample, and here with all invariant ones.
\end{remark}

\begin{remark}
In \cite[Theorem 1]{goodviews}, with one test per view, every optimal encoder separates views of one scene at the weight $0.02$. This does not contradict Theorem \ref{thm:perview}: there the batches are drawn independently from two scenes, so scenes are repeated, and a positive pair can show two different scenes. In \cite[Theorem 2]{goodviews} every optimal encoder keeps nuisance at the weight $0.02$, with $2+6$ views and one test on all views. There two scenes have probability $1/4$ each, so scenes occur many times in a batch, and the embeddings are whitened exactly. Theorem \ref{thm:all} excludes repeated scenes and does not whiten. Repeated scenes alone are enough to break the bound. If all 256 images of a batch show the same scene, every invariant encoder has a loss of at least $\lambda M\sum_jw_j(1-g_j)^2=16.47$ at the weight $0.02$ with $2+6$ views. For a nuisance rich enough to generate a normal vector, an encoder that sends every view to an independent standard normal vector has the loss $5/4+\lambda\sum_jw_j(1-g_j^2)=1.27$.
\end{remark}

\begin{remark}
An optimal encoder that ignores the nuisance need not be unique up to rotation and need not keep all information on the scene. For equally likely scenes, or a law of $S$ without atoms, its loss depends only on the law of its embedding, so scenes can be exchanged freely.
\end{remark}

\begin{remark}
An encoder that cannot tell global from local views has $v_g=v_l$ and $D=0$. For such encoders the proof of Theorem \ref{thm:all} gives the safe range $\lambda C\le(V-2+V/G)/(V(V-1))$. It is never smaller than \eqref{eq:safe}, and strictly larger unless $V=2G$ or all views are global. For $2+6$ views it is $\lambda\le0.0734$. We did not study its sharpness, and it is not part of the formal proof.
\end{remark}

\section{Formal proof}

Theorems \ref{thm:perview} to \ref{thm:finite} are proved in Lean 4 \cite{lean} with the library Mathlib \cite{mathlib}, including the value $C=2.4318$ with an error below $0.00005$ and the three numerical cases of Theorem \ref{thm:finite}. Table \ref{tab:safe}, the remarks and the simulation below are not part of the formal proof.

Some details of the formal statements differ from the text. A finite loss is stated as integrability of the invariance term, since the normality test is bounded. In Theorem \ref{thm:sharp} the formal proof replaces the compactness argument by a direct estimate and rotates in a fixed plane. This theorem is also formalized for general nodes, under the conditions $w_j\ge0$, $2\sum_jw_jt_j^2g_j<C$ and two nodes of positive weight with different $t_j^2>0$. In Theorem \ref{thm:finite} the maximum over $a$ is written as an existence statement, and the invariant encoders have finite second moments. This excludes none of them up to null sets, because with a local view an invariant encoder is almost surely constant for each scene. For each theorem there is a formal example that satisfies its assumptions. For Theorem \ref{thm:sharp} it uses the nodes of the package with 256 images per batch, $2+6$ views, $d=2$ and $\lambda=0.1$.

No unproved hypothesis is assumed, and the proofs use only the three standard axioms of Lean (propositional extensionality, choice and the soundness of quotients). They were checked with Lean 4.36.0-rc1 and Mathlib at revision \texttt{d875a8de}. The repository \url{https://github.com/ssenge/LAIF} contains them in the folder \texttt{laif/sigreg-weight-nuisance-threshold}, together with a program that computes $C$ and Table \ref{tab:safe}, evaluates the condition \eqref{eq:finite}, and checks the comparison in the proof of Theorem \ref{thm:all} by exact enumeration on 400 random encoders with two or three scenes. It also compares the expected loss of the noisy encoder of Theorem \ref{thm:finite} with a simulation of the loss as in the package ($d=16$, 64 scenes, $2+6$ views, $\lambda=0.1$): in the mean over the $y_i$, $0.7895$ computed and $0.7897\pm0.0042$ simulated (mean and standard error over 1500 batches).

\section{Scope}

The theorems concern expected losses and optimal encoders over all measurable maps. They say nothing about a restricted network or about what training finds. The encoder may depend on the type of the view, global or local. The assumptions are strict. The nuisance is redrawn independently for every view, and the scene can be read off from every view. Small local crops do not show the whole scene, and what they do not show is not covered. A nuisance shared by all views of an image counts as part of the scene. Scenes that occur twice in a batch are not covered, and neither is batch normalization in the encoder, which makes an embedding depend on the batch. Below the threshold an encoder may still lose information on the scene.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from Anthropic, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}